\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,xcolor,hyperref,url}
\calclayout
\definecolor{ink}{rgb}{0.03,0.21,0.32}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Two correlation matrices decide separability in a three-qubit family},pdfauthor={Jon McBee}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}

\newcommand{\RR}{\mathbb R}

\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\title[Two correlation tests for three qubits]{Two correlation matrices decide separability in a three-qubit family}
\author{Jon McBee}
\address{Independent Researcher, Coracle}
\thanks{ORCID \href{https://orcid.org/0009-0000-7524-4470}{0009-0000-7524-4470}. Unrefereed preprint.}
\date{December 13, 2026}
\begin{document}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ot}{\otimes}
\newcommand{\ii}{\mathrm i}
\newcommand{\K}{\mathcal K}
\newcommand{\one}{\mathbf 1}
\newcommand{\LH}{\mathcal L}
\newcommand{\iprod}{\mathcal D}
\newcommand{\sph}{\mathbb S}
\newcommand{\g}{\gamma}

\begin{abstract}
We describe the full separability region of a five-dimensional
ball of three-qubit states containing all the unextendible
product basis states up to local bases. Two $3\times3$ complex
correlation matrices give an exact test. Their direct sum has
the smallest size possible for a Hermitian linear matrix
inequality in the given coordinates. Every separable state in
the ball is a convex combination of at most two orbits of four
product states each. The number of terms can always equal the
rank. This gives the threshold under independent local
depolarization, including the exact set of triples of noise
levels which destroy the entanglement of every three-qubit
unextendible product basis state.
\end{abstract}
\maketitle

\section{The ball and the result}
Use the real Pauli matrices $Z=\diag(1,-1)$ and
$X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
in a local frame at each qubit. Juxtaposition denotes tensor
product. In order, set
\[
        P=(XXI,\,ZIX,\,IZZ,\,ZXZ,\,XZX),
        \qquad x=(A,B,C,U,V)\in\RR^5,\qquad
        \rho(x)=\frac{I+x\cdot P}{8}.
\]
Write $\|x\|$ for the Euclidean norm. The five strings
anticommute in pairs, so $(x\cdot P)^2=\|x\|^2 I$. Since
each is traceless, $\rho(x)$ has eigenvalues
$(1\pm\|x\|)/8$, four of each counting multiplicities.
The physical region is the unit ball, and all these states
are invariant under every partial transpose in these bases.
We consider full separability, meaning a convex combination
of projectors on pure three-site products. The least number
of such terms is the length.

\begin{theorem}\label{thm:body}
For each physical $x$ the following are equivalent.
\begin{enumerate}
\item $\rho(x)$ is fully separable.
\item Both of the following complex correlation matrices are
positive semidefinite for $\sigma=\pm1$
\begin{equation}\label{eq:L}
 L_\sigma(x)=\begin{pmatrix}
 1&A&B\\
 A&1&\sigma C+\ii(U+\sigma V)\\
 B&\sigma C-\ii(U+\sigma V)&1
 \end{pmatrix}.
\end{equation}
\item $\|x\|^2+2|UV-ABC|\le1$.
\end{enumerate}
Each separable state in this family has length equal to its
rank, four on the sphere and eight in the interior of the ball.
\end{theorem}

The proof also gives two product orbits for each interior
separable state. The distinction between the sphere and
the interior refers throughout to the physical ball.

\subsection*{Relation to previous results}
Bennett and coauthors introduced unextendible product bases
(UPBs) and their bound entangled states \cite{BB}.
Bravyi classified the three-qubit UPBs \cite{Br}.
Qian and Zhang \cite[Section 4]{QZ} reduced the white-noise
problem for this class to the convex hull of an orbit image,
characterized the image and found the threshold by a
determinant inequality. They also gave an eight-term
decomposition at that threshold. Their second discussion
question \cite[Section 6, item 2]{QZ} concerns local depolarization. For an earlier
sufficient range for a UPB under equal local depolarization
see Filippov, Melnikov and Ziman \cite[Table I and note 86]{FMZ}.
Their note does not specify the angles. Wan and Guo
\cite{WG} study the canonical Shifts witness. We use the five coordinates of
Qian and Zhang in real Pauli frames. The two tests
in \eqref{eq:L} describe the entire hull, and a common chord
of two quadrics gives the length. We derive individual and
worst-case local noise laws below. The white-noise value
$1-1/\sqrt2$ occurs already for known GHZ-diagonal examples
\cite{Gu,HK,QZ}. Our optimization is limited to the ball above.

\section{Product orbits}
Take the three nontrivial characters of $\K=(\mathbb Z/2)^2$,
denoted $a,b,c$ with $abc=1$. Act on the Pauli directions
$X,Z$ by the respective signs
\[
                 (a,b),\qquad (a,c),\qquad (b,c)
\]
at sites one, two and three. Every pair of signs is realized
by a local unitary conjugation, using the two Pauli matrices
and their product. The strings in $I,X,Z$ fixed by the group
are the identity and precisely the five strings above. Indeed
a fixed pair has the same character twice, and a fixed triple
has all three characters.

Every fully separable state in this real section is a
mixture of real products. Average each product over all
partial transposes. On each site this replaces a projector
by its real part, a positive real symmetric matrix.
Diagonalize locally. Averaging the resulting real products
over $\K$ preserves $\rho(x)$. For unit real qubit vectors
with $(X,Z)$ expectations $(s_j,c_j)$, $s_j^2+c_j^2=1$,
the orbit average is $\rho(m)$ with
\begin{equation}\label{eq:image}
    m=(s_1s_2,c_1s_3,c_2c_3,c_1s_2c_3,s_1c_2s_3).
\end{equation}
Thus the separable region is the convex hull of this image.

\begin{lemma}[Qian and Zhang \cite{QZ}]\label{lem:image}
The image in \eqref{eq:image} is
$\mathcal M=\{x:\|x\|=1,\ UV=ABC\}$.
\end{lemma}
\begin{proof}
We recall their inverse for use in the construction. Both
equations follow by multiplication. Conversely, if
$|A|,|B|,|C|<1$, set
\[
 c_1^2=\frac{B^2+U^2}{1-C^2},\qquad
 c_2^2=\frac{C^2+V^2}{1-B^2},\qquad
 c_3^2=\frac{C^2+U^2}{1-A^2}.
\]
The values lie in $[0,1]$. Substitution using
$U^2V^2=A^2B^2C^2$ and the norm equation gives the five
squared coordinates in \eqref{eq:image}. For instance
$(A^2+V^2)(A^2+U^2)=A^2(1-C^2)(1-B^2)$.
For the signs, each of the six variables occurs in exactly
two products, encoded by an edge between their two labels.
The graph on the five products is the connected complete
bipartite graph with sides of sizes three and two. Edge
signs realize every sign list of even parity, by working
from the leaves of a spanning tree. The relation $UV=ABC$
gives that parity when no product is zero. Otherwise complete
the signs at zero products arbitrarily to have even parity.
If one of $|A|,|B|,|C|$ equals one, choose the two corresponding
factors of absolute value one and the other two components
at those sites zero. This realizes the required point.
\end{proof}

\section{Two inequalities and one chord}
The determinants in \eqref{eq:L} are
\begin{equation}\label{eq:det}
 F_\sigma(x)=1-A^2-B^2-C^2+2\sigma ABC-(U+\sigma V)^2
            =1-\|x\|^2-2\sigma(UV-ABC).
\end{equation}
For $x$ in the physical ball, nonnegativity of these
determinants suffices for the two matrices to be PSD.
Indeed $|A|,|B|,|C|\le1$, and
\[
      (\sigma C-AB)^2+(U+\sigma V)^2
          \le(1-A^2)(1-B^2)
\]
also implies $C^2+(U+\sigma V)^2\le1$ by
$2\sigma ABC\le A^2+B^2$. Conversely the two PSD conditions
imply the norm bound by adding their determinants.

Both determinants vanish on $\mathcal M$. The two matrix
inequalities hold there and thus on the whole convex hull.
For sufficiency fix $A,B,C$. In coordinates
$P'=U+V$, $Q'=U-V$ the determinant inequalities form a
rectangle. At each corner both determinants vanish, so the
corner belongs to $\mathcal M$. This proves all equivalences
in Theorem~\ref{thm:body}.

\begin{lemma}\label{lem:chord}
Every point of this hull lies on a segment between two points
of $\mathcal M$. One may prescribe any two of $A,B,C$
to be unchanged at both endpoints.
\end{lemma}
\begin{proof}
By symmetry choose $A,C$. Put $t=B$, $a=AC$,
$s=(1-A^2)(1-C^2)$, $u=U+V$ and $v=U-V$. Then
\[
          F_+=s-(t-a)^2-u^2,\qquad F_-=s-(t+a)^2-v^2 .
\]
If one determinant is zero, a rectangle edge suffices.
Otherwise arrange $R=F_+/F_-\ge1$, interchanging $u,v$ and
negating the auxiliary $a$ if needed.

We exhibit a line through the point with $F_+=RF_-$ along
its entire length. For $R=1$ the equation is
$4at=u^2-v^2$. If $a\ne0$ take the direction
$((u-v)/(2a),1,1)$ in $(t,u,v)$, and if $a=0$ take $(1,0,0)$.
For $R>1$ put
\[
     \xi=\sqrt{R-1}\left(t+\frac{R+1}{R-1}a\right),
                   \qquad \eta=\sqrt R\,v .
\]
The equation becomes
\[
           \xi^2+\eta^2-u^2=(R-1)s+\frac{4Ra^2}{R-1}>0.
\]
Choose a planar unit vector $n$ with $(\xi,\eta)\cdot n=u$.
The line of direction $(n,1)$ in $(\xi,\eta,u)$ remains
on the indicated level, by expanding the squares.

In each case $F_+$ along the line is a strictly concave
quadratic positive at the given point. Its two roots give
the simultaneous boundary points. If those parameters are
$t_-<0<t_+$ with the given point at parameter zero, the
weight of the first is $t_+/(t_+-t_-)$. Undo any interchange.
\end{proof}

Each endpoint is an average of four product states by
Lemma~\ref{lem:image}. Since a sum of $k$ pure projectors
has rank at most $k$, this proves the length assertion.

\begin{proposition}
In the original five variables, every single Hermitian affine
pencil describing this region without auxiliary variables
has size at least six. This is attained by $L_+\oplus L_-$.
\end{proposition}
\begin{proof}
Compress off any common kernel. The constant term at the
origin must then be positive definite. Indeed, for any
kernel vector, positivity at small opposite perturbations
forces zero quadratic form at both points, hence both
matrices kill that vector. Varying the direction shows
it lies in the common kernel. The determinant polynomial is
therefore nonzero and vanishes on the boundary of the region.

Each $F_\sigma$ divides this polynomial. In the independent
variables $P',Q'$ used above, divide by $F_+$ as a monic
quadratic up to sign in $P'$. For an open set of small
$A,B,C,Q'$ both distinct roots are boundary points, since
$F_->0$ there. The affine remainder vanishes at two distinct
values, so both coefficients vanish on an open set and
are identically zero. For $F_-$ use $Q'$ instead. The two
factors are relatively prime, since any common divisor is
independent of both $P',Q'$ and divides the constant leading
coefficient. The determinant thus has degree at least six.
\end{proof}

\section{Independent depolarization of UPB states}
Write $|t\rangle=(\cos t,\sin t)^T$. In Bravyi's form
\cite{Br} the four orthogonal products of a three-qubit UPB
are
\[
 |0,0,0\rangle,\quad |\tfrac\pi2,\theta_2,\theta_3\rangle,\quad
 |\theta_1,\tfrac\pi2,\theta_3+\tfrac\pi2\rangle,\quad
 |\theta_1+\tfrac\pi2,\theta_2+\tfrac\pi2,\tfrac\pi2\rangle,
\]
using angle labels in all three positions, with
$0<\theta_j<\pi/2$. If $\Pi$ is the sum of the four projectors,
the associated state is $(I-\Pi)/4$. Choose the Pauli frames
so the expectations at angle $t_j$ are
$(\sin(2t_j-\theta_j),\cos(2t_j-\theta_j))$. The four products
form one orbit of the sign action. Put
\begin{align*}
 a&=\sin\theta_1\sin\theta_2,&
 b&=\cos\theta_1\sin\theta_3,&
 c&=\cos\theta_2\cos\theta_3,\\
 e&=\cos\theta_1\sin\theta_2\cos\theta_3,&
 f&=\sin\theta_1\cos\theta_2\sin\theta_3,&
 s&=\prod_j\sin(2\theta_j).
\end{align*}
The orbit average $\Pi/4$ has vector $(a,-b,c,-e,f)$.
The state has its negative. Here
$abc=ef=s/8$ and $a^2+b^2+c^2+e^2+f^2=1$.

At site $j$ apply the channel
$H\mapsto r_j H+(1-r_j)\tr(H)I/2$ with $0\le r_j\le1$.
Write $x_j=r_j^2$ and
\[
             \alpha=x_1x_2,\quad \beta=x_1x_3,\quad
             \g=x_2x_3,\quad D=x_1x_2x_3 .
\]
\begin{theorem}\label{thm:noise}
After these channels, full separability is equivalent to
\begin{equation}\label{eq:law}
        \Phi=\alpha a^2+\beta b^2+\g c^2+D(e^2+f^2+4ef)\le1 .
\end{equation}
For equal retentions $r$, put $x=r^2$, $S=a^2+b^2+c^2$.
The largest separable retention is the square root of the
unique root in $(0,1)$ of
\begin{equation}\label{eq:root}
                  Sx^2+(1-S+s/2)x^3=1.
\end{equation}
The smallest such root over all UPBs solves $3x^2(1+x)=4$.
It occurs only at $\theta_1=\theta_2=\theta_3=\pi/4$,
the Shifts basis up to local choices.
\end{theorem}
\begin{proof}
Each Pauli coefficient acquires the product of the retentions
on its support. The two cubic and quadratic monomials $ABC$
and $UV$ in the test both acquire the factor $D$. Their
original values are $ef$ and $-ef$. This proves
\eqref{eq:law}. The common-retention expression increases
strictly from zero to $1+s/2>1$. Also $S\le1-s/4$ by
$e^2+f^2\ge2ef$. Hence for $x\in[1/3,1]$,
\[
       \Phi\le x^2\left(1+\tfrac{s}{4}(3x-1)\right)
          \le\tfrac34x^2(1+x).
\]
The latter increases through one in $(1/3,1)$. Equality at
that point requires $s=1$, attained by the indicated basis.
\end{proof}

For comparison, global white noise multiplies all five
coordinates by the same retention $t$. The test becomes
$t^2+(s/4)t^2(1+t)\le1$, equivalent to
$s t^2+4t\le4$. This recovers the result of \cite{QZ}.

\subsection{When does a given channel work for every UPB?}

\begin{theorem}\label{thm:profile}
Put $p=3D-\alpha$, $q=3D-\beta$, $h=3D-\g$.
If $p,q,h>0$ and $1/p,1/q,1/h$ are the side lengths of
a nondegenerate triangle, the supremum of $\Phi$ over UPBs is
\begin{equation}\label{eq:opt}
       3D-\frac{p+q+h}{2}+
              \frac14\left(\frac{pq}{h}+\frac{ph}{q}
                                      +\frac{qh}{p}\right).
\end{equation}
In all other cases the supremum is
$\max(\alpha,\beta,\g)$. All UPB outputs are fully separable
if and only if this supremum is at most one.
\end{theorem}
\begin{proof}
Allow limiting angles, since the open cube is dense.
By Lemma~\ref{lem:image} the triples of nonnegative magnitudes
$a,b,c$ obtained are precisely
\[
                    a^2+b^2+c^2+2abc\le1 .
\]
Indeed the missing nonnegative $e,f$ are determined up to
order by their sum of squares and product. Apply the lemma
to $(a,-b,c,-e,f)$ and take absolute values of the local
sines and cosines to recover angles in the closed cube.
Now
\[
       \Phi=D+(\alpha-D)a^2+(\beta-D)b^2+(\g-D)c^2+4Dabc.
\]
All coefficients are nonnegative, so the maximum occurs
somewhere on $a^2+b^2+c^2+2abc=1$. There $e=f$ and the
expression is $3D-pa^2-qb^2-hc^2$. If the least of $p,q,h$
is nonpositive, the minimum of the weighted sum is that
least value, since $a^2+b^2+c^2\le1$ and a coordinate
vertex attains the bound.

Assume now $p,q,h>0$. For any boundary point take planar unit
vectors $z_1,z_2,z_3$ with pairwise inner products
\[
        z_2\cdot z_3=2a^2-1,\qquad z_1\cdot z_3=2b^2-1,
        \qquad z_1\cdot z_2=2c^2-1.
\]
The two-by-two principal minors of the proposed Gram matrix
are nonnegative and its determinant is
$4(4a^2b^2c^2-(1-a^2-b^2-c^2)^2)=0$, proving existence.
Expansion gives a certificate
\begin{align*}
  pa^2+qb^2+hc^2
  &=H+\tfrac{pqh}{4}\|z_1/p+z_2/q+z_3/h\|^2,\\
  H&=\tfrac12(p+q+h)-\tfrac14(pq/h+ph/q+qh/p).
\end{align*}
If the reciprocal lengths form a strict triangle, choose
$z_1,z_2,z_3$ along its oriented sides in cyclic order.
The sum in the norm is then zero. Indeed if $L,M,N$ are
the opposite angles, take
$a=\sin(L/2)$, $b=\sin(M/2)$, $c=\sin(N/2)$.
These give the required inner products and the boundary
equation since $c=\sqrt{(1-a^2)(1-b^2)}-ab$.
All five magnitudes are positive, giving an actual UPB.
Otherwise the triangle inequality gives a lower bound for
the norm equal to the longest reciprocal minus the sum of
the other two. Attain it by taking the vector corresponding
to the longest reciprocal opposite to the other two.
The matching vertex has one of $a,b,c$ equal to one and the
other two zero, with cost $\min(p,q,h)$. This proves the
formula, including degenerate profiles by the preceding
cases.
\end{proof}

\begin{example}
For $(r_1,r_2,r_3)=(3/4,1,1)$ the Shifts score is $61/64$.
The choice $\theta_1=\pi/4$ and
$\sin^2\theta_2=\sin^2\theta_3=2/11$ gives
$a^2=b^2=1/11$, $c=9/11$ and $e=f=3/11$.
Its score is $45/44$, attaining \eqref{eq:opt}. Thus a
channel can disentangle Shifts while preserving entanglement
of a less symmetric UPB.
\end{example}

\section{Scope of the robustness result}
For a unit vector $y\in\RR^5$ consider $\rho(ty)$ with
$0\le t\le1$. Write $x=ty$. Then
\[
     2|UV-ABC|\le U^2+V^2+2|ABC|\le\|x\|^2.
\]
Indeed $2|ABC|\le 2(A^2+B^2+C^2)^{3/2}/(3\sqrt3)$.
Thus $t\le1/\sqrt2$ guarantees full separability in the
entire ball. Equality in the bound for nonzero $x$ requires
$A=B=C=0$ and $|U|=|V|$. For a unit direction of this
form the separable radial interval ends exactly at
$1/\sqrt2$. All other directions are still separable
slightly beyond this value by continuity. This identifies
all maximizers in this family. It does not optimize over
rank-four PPT entangled states outside it.

These four directions are locally unitarily equivalent to
a known GHZ-diagonal example. For $D_\pm=(X\pm Y)/\sqrt2$
with $Y$ the third Pauli matrix,
\[
 \frac{D_-D_+D_++D_+D_-D_-}{\sqrt2}
     =\frac{XXX+XYY-YXY-YYX}{2}.
\]
Any ordered pair of orthogonal Pauli directions can be
rotated to another such pair at each site. Sign choices
are included by orienting the third axis accordingly.

The determinant tests concern the five-dimensional section.
They do not give a semidefinite representation of the full
three-qubit moment cone. The size bound concerns one complex
Hermitian pencil in these variables, with no projection
from a higher-dimensional feasible set.

\section*{Verification and disclosure}
The accompanying Python programs check the determinant and
channel identities, chord constructions and finite examples
using exact arithmetic. The general results rely on the
written proofs. OpenAI Codex contributed extensively to the
mathematical arguments, computations and writing. This preprint
is primarily AI-generated and has not undergone human review.

\end{document}